\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amssymb,graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The two-sensor theorem},pdfauthor={Bernabé Hinojosa}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Gp}{G^{+}}
\newcommand{\Gs}{G^{*}}
\newcommand{\step}[2]{\medskip\noindent\textbf{Step #1: #2}}

\title[The two-sensor theorem]{The two-sensor theorem: a necessary and sufficient topological condition for locating a leak with two pressure sensors}
\author{Bernabé Hinojosa}
\address{Independent researcher, Spain}
\urladdr{https://bernabehinojosa.com}
\thanks{ORCID: \href{https://orcid.org/0009-0008-4688-7520}{0009-0008-4688-7520}}
\date{2 January 2027}
\keywords{leak localization, water distribution networks, identifiability, planar graphs, Tutte embedding, nonlinear networks}
\subjclass[2020]{05C10, 05C40, 94C15, 76B75}

\begin{document}

\begin{abstract}
A single leak of known size occurs at an unknown point of a pipe network with one fixed-head source. Two pressure sensors are read once, without error. We determine exactly when the two readings identify the leak point, whatever that point is. Join a new vertex to the source and to the two sensors, and suppress the vertices of degree two. The leak is always identified if and only if the resulting graph is a triple edge or a simple, planar, 3-connected graph. The criterion does not involve the pipes: for a given layout, either every choice of strictly increasing head-loss laws works or none does. Sufficiency is an application of Tutte's theorem on barycentric drawings to a secant linear network. Necessity combines a topological argument on small separators with the observation that an injective pair of readings is itself a planar drawing of the network. The criterion can be tested in linear time. All computations use public data and computer-generated networks.
\end{abstract}

\maketitle

\section{Introduction}

Model-based leak localization compares measured pressures with the pressures that a hydraulic model predicts for each possible leak position. Before asking how well a method copes with noise, one may ask whether the problem has a unique answer at all. If two different leaks produce the same readings, no method can tell them apart.

This question has been studied for particular structures. Moln\"o and Sandberg showed that parallel pipes can make the problem ill-posed \cite{MS24a}, and then gave conditions on the graph and on the sensor positions for general potential flow networks \cite{MS24b}. Chapter~6 of Moln\"o's licentiate thesis \cite{M24}, which is based on \cite{MS24b}, shows that each one-way sub-path between two sensors contains at most one plausible leak position; pipes that are not one-way are left open. Chapter~7 of the doctoral thesis \cite{M26} proves a sufficient condition, in terms of node-disjoint paths, for two given leak positions to be distinguishable under every hydraulic state. That thesis points out that the condition is not necessary in general.

Here we fix the smallest sensor set that can work in general, two sensors in addition to the source, and ask for uniqueness over the whole network. In this case the answer is exact (Theorem~\ref{thm:main}). It depends only on the layout of the network and on the positions of the source and the sensors.

Two features may be of interest. First, planarity is not an assumption made for convenience: it is part of the answer. If the augmented graph cannot be drawn without crossings, there are two leaks with identical readings for \emph{every} choice of pipes. Second, the pair of readings, seen as a point of the plane that moves with the leak, draws the network. Uniqueness means that the drawing has no crossings (Figure~\ref{fig:one}).

\begin{figure}[ht]
\centering
\includegraphics[width=.86\textwidth]{figure1.pdf}
\caption{Two networks (left) and the curve traced by the two readings as the leak moves along every pipe (right), computed for linear pipes on artificial networks. Square: source. Large dots: sensors. In (a) the augmented graph is planar and 3-connected, and no two leaks share a reading. In (c) the augmented graph is $K_{3,3}$; the circle in (d) marks two different leaks, on different pipes, with the same readings. The conductances were chosen for legibility; by Theorem~\ref{thm:main}, others would change the shapes but not the conclusion.}
\label{fig:one}
\end{figure}

\section{Setting and result}

Let $G$ be a finite connected graph; loops and parallel edges are allowed. Its edges are pipes, and $\abs G$ denotes $G$ with its edges regarded as segments. On a pipe $uv$ the head loss is $h(u)-h(v)=\varphi(Q)$, where $Q$ is the flow from $u$ to $v$ and $\varphi$ is a continuous, strictly increasing bijection of the real line with $\varphi(0)=0$. Each pipe is uniform: a part of it of relative length $\lambda$ has head loss $\lambda\varphi(Q)$. Nothing else is assumed about the laws $\varphi$, which may differ from pipe to pipe.

One vertex $s$, the source, has a fixed head. Every other vertex has a fixed demand. The sensors are at two vertices $m_1$ and $m_2$, and the three \emph{terminals} $s,m_1,m_2$ are distinct. We write $T$ for the set of terminals. A single leak withdraws a known flow $q>0$ at a point $x$ of $\abs G$. The heads exist and are unique, since the flows are given by the minimum of a strictly convex coercive function, and the heads at the vertices of $G$ depend continuously on $x$.

We say that the sensors \textbf{locate every leak} if the map $x\mapsto(h(m_1),h(m_2))$ is injective on $\abs G$. A leak at $s$ changes no head and is included as the ``no leak'' state.

Let $\Gp$ be $G$ together with a new vertex $w$ joined to the three terminals. Let $H$ be the graph obtained from $\Gp$ by suppressing all vertices of degree~2, that is, by replacing each of them and its two edges by a single edge. The vertex $w$ has degree~3 and remains. A \emph{triple edge} is the graph with two vertices joined by three edges.

\begin{theorem}[Two-sensor theorem]\label{thm:main}
Two sensors locate every leak if and only if $H$ is a triple edge or a simple, planar, 3-connected graph.
\end{theorem}

Since the condition does not mention the laws $\varphi$, the demands or $q$, we obtain:

\begin{corollary}\label{cor:pipes}
For a given graph $G$ and given positions of the source and the sensors, either the sensors locate every leak for every choice of head-loss laws, demands and leak size, or they fail for every choice.
\end{corollary}

Planarity and 3-connectivity can be tested in linear time \cite{HT74,HT73}, so the criterion is easy to check on large networks.

\section{Two tools}

\subsection*{The secant network}
Compare the states with the leak at $x$ and at $y$, with $x$ and $y$ added as vertices. Let $\delta$ be the difference of the two head functions. On each pipe or part of a pipe, the change of flow and the change of head loss have the same sign and vanish together, because $\varphi$ is strictly increasing. Let $c>0$ be their quotient, or any positive number if both vanish. Then $\delta$ is the potential of the \emph{linear} network with conductances $c$, with a flow $q$ injected at one of the points $x,y$ and withdrawn at the other, zero net flow at every other vertex, and $\delta(s)=0$. The net flow is zero at $s$ as well, because the source supplies the total demand plus $q$ in both states. The conductances depend on $x$ and $y$, but this does no harm below. The same construction applies to the comparison with the state without leak, except that the supply at $s$ then changes by $q$.

Let $K$ be the Green function of a linear network grounded at $s$: $K(\cdot,v)$ is the potential caused by a unit flow injected at $v$ and withdrawn at $s$. It is symmetric and nonnegative, and $K(\cdot,v)$ attains its maximum at $v$.

\subsection*{Regions attached at two points}

\begin{lemma}\label{lem:region}
Let $Z$ be a connected closed part of $\abs G$, a union of edges or of parts of edges, and let $B\subset Z$ be a nonempty set of at most two points that contains every point of $Z$ in the closure of its complement and every terminal in $Z$. (A terminal in $B$ may be an interior point of $Z$.) If $Z$ contains a cycle, or a point with three branches in $Z$, then there are two leaks in $Z$ with the same readings.
\end{lemma}

\begin{proof}
If $B=\{i,j\}$, let $F(x)=h(i)-h(j)$ when the leak is at $x$; if $B$ has one point, let $F$ be constant. $F$ is continuous. Neither a circle nor a closed ``Y'' can be mapped injectively and continuously into the real line, so there are $x\ne y$ in $Z$ with $F(x)=F(y)$. Then $\delta$ takes a single value $k$ on $B$. Outside $Z$ the net difference flow vanishes at every vertex, and every component of the outside reaches $Z$ at points of $B$, because $G$ is connected. By the maximum principle $\delta=k$ outside $Z$, if there is anything outside. The source is outside $Z$ or in $B$, and $\delta(s)=0$, so $k=0$. The sensors are also outside $Z$ or in $B$. Hence their readings agree.
\end{proof}

\section{Necessity}

Assume that the sensors locate every leak.

\step{1}{$\Gp$ has no vertex of degree 1.} Such a vertex is a non-terminal end of a pendant pipe. Moving the leak along that pipe does not change the heads in the rest of the network, which contains all the terminals. So $H$ has minimum degree at least~3.

\step{2}{$H$ has no loops.} A loop at a vertex other than $w$ is a cycle without terminals, except possibly the vertex at which it is attached, and Lemma~\ref{lem:region} applies. A loop at $w$ would use two of the three edges at $w$, and the two terminals on it would be separated in $G$ from the third.

\step{3}{Parallel edges.} If $u$ and $v$ are both different from $w$, two parallel edges $uv$ of $H$ form a cycle whose interior points are not terminals, attached to the rest at $u$ and $v$. Lemma~\ref{lem:region} applies.

Suppose now that several edges of $H$ join $w$ to $v$.
\begin{itemize}
\item \emph{All three do.} If nothing else is attached to $v$, then $H$ is a triple edge. Otherwise the rest is attached only at $v$, has no terminals except possibly $v$, and has no vertex of degree~1 by Step~1. So it contains a cycle, and Lemma~\ref{lem:region} applies.
\item \emph{Exactly two do.} Let $t$ be the terminal on the third edge at $w$, and let $Z$ be the part of $G$ attached at $v$ apart from the pendant paths that lead to the first two terminals. Then $t\in Z$, the rest of $G$ meets $Z$ only at $v$, and the only terminals in $Z$ are $t$ and possibly $v$. Take $B=\{v,t\}$. By Lemma~\ref{lem:region}, $Z$ has no cycle and no branching, so it is a path. By Step~1 its ends are $v$ and $t$. But then all three edges at $w$ lead to $v$ after suppression, a contradiction.
\end{itemize}
So $H$ is a triple edge or a simple graph. Assume from now on that it is simple.

\step{4}{$H$ is 3-connected.} A simple graph of minimum degree at least~3 has at least four vertices. Suppose that a set $D$ of at most two vertices separates $H$.
\begin{itemize}
\item $w\notin D$. Let $C$ be a component of $H-D$ that does not contain $w$. No edge joins $C$ to $w$, so $C$ and its edges to $D$ contain no terminal outside $D$. Let $Z$ be their union and take $B=D\cap Z$. Any vertex of $C$ has at least three branches in $Z$, and Lemma~\ref{lem:region} applies.
\item $w\in D$. Since $G$ is connected, $D=\{w,v\}$. There are at least two components of $H-D$ and three edges at $w$, so some component $C$ receives at most one edge from $w$. Let $t$ be the terminal on that edge, if there is one. Let $Z$ be the union of $C$, its edges to $v$, and the part of the edge from $w$ that lies in $G$ up to $t$. The rest of $G$ meets $Z$ only at $v$, and $Z$ contains no terminals other than $t$ and possibly $v$. Take $B=\{v,t\}$, or $B=\{v\}$ if there is no $t$. If $C$ were a single vertex, it would have degree at most~2, because $H$ is simple. So $C$ has a vertex that is not joined to $w$. It has at least three branches in $Z$, and Lemma~\ref{lem:region} applies.
\end{itemize}
Both cases contradict the assumption.

\step{5}{$H$ is planar.} Let $b_i(x)$ be the drop of head at $m_i$ caused by a leak at $x$, with respect to the state without leak. By assumption $b=(b_1,b_2)$ is an injective continuous map from the compact space $\abs G$ to the plane. So it is a homeomorphism onto its image: a drawing of $G$ without crossings, with $b(s)=(0,0)$.

Comparing with the state without leak, $b_i(x)=q\,K(m_i,x)\ge 0$, where $K$ belongs to the corresponding secant network. Comparing the leak at $x$ with the leak at $m_i$, we get
\[
b_i(m_i)-b_i(x)=q\,\bigl(K(m_i,m_i)-K(m_i,x)\bigr)\ge 0 .
\]
So the drawing lies in the quadrant $b_1,b_2\ge 0$, the largest value of $b_1$ is attained at $m_1$, and the largest value of $b_2$ at $m_2$.

Consider three rays: from $b(m_1)$ to the right, from $b(m_2)$ upwards, and from $(0,0)$ in the direction $(-1,-1)$. Apart from their origins they do not meet the drawing: along them $b_1$ exceeds its maximum, $b_2$ exceeds its maximum, and both coordinates are negative, respectively.
They do not meet each other either: a common point of the first two would force $b(m_1)=b(m_2)$. Adding the point at infinity of the sphere as $w$ gives a drawing of $\Gp$ without crossings. Hence $\Gp$ and $H$ are planar. \qed

\section{Sufficiency}

Suppose that $H$ is as in Theorem~\ref{thm:main} and that leaks at $x\ne y$ give the same readings. Take the secant network, with $x$ and $y$ as vertices, and its Green function $K$. Since $\delta$ vanishes at both sensors and $K$ is symmetric, $P(x)=P(y)$, where
\[
P(v)=\bigl(K(v,m_1),K(v,m_2)\bigr).
\]
At every non-terminal vertex $P$ is a weighted average, with positive weights, of its values at the neighbours. The points $P(s)=(0,0)$, $P(m_1)$, $P(m_2)$ are not collinear, because a $2\times2$ principal minor of a positive definite matrix is positive. We show that $P$ is injective, a contradiction.

\medskip\noindent\textbf{Triple edge.} Then $G$ is a ``Y'' whose three ends are the terminals, or a path that contains the terminals and ends at two of them. $P$ maps the ``Y'' to three segments from an interior point of the triangle to its corners, and the path to two sides of the triangle. In both cases $P$ is injective.

\medskip\noindent\textbf{Simple, planar, 3-connected.} Let $\Gs$ be obtained from $G$ by suppressing the non-terminal vertices of degree~2 and adding the three edges between terminals; an edge that was already there is identified with the new one. If $\Gs$ has only three vertices, $P$ maps $G$ into the sides of the triangle, injectively. Otherwise we claim that $\Gs$ is simple, planar, 3-connected, and has the triangle on $T$ as a face.

Replacing $w$ and its three edges by a triangle can be done inside a small neighbourhood of them, so planarity and the face are clear. $\Gs$ is simple because $H$ is. For connectivity, call a terminal \emph{pendant} if it has degree~1 in $G$, and let $c(t)$ be the only neighbour of a pendant terminal $t$ after suppression. The vertices of $\Gs$ that are not pendant terminals are the vertices of $H$ other than $w$. Delete a set $X$ of two vertices.
\begin{itemize}
\item \emph{Two surviving vertices that are not pendant terminals are still connected.} If $X$ contains no pendant terminal, take a path in $H-X$ and replace a passage through $w$ by a side of the triangle. If $X$ contains one pendant terminal and a vertex $z$, note that $H-z$ is 2-connected, so it remains connected when one edge at $w$ is removed. If $X$ consists of two pendant terminals, $H$ remains connected when two edges at $w$ are removed, because it is 3-edge-connected.
\item \emph{A surviving pendant terminal $t$ is connected to one of them.} It is adjacent to $c(t)$ and to the other two terminals, and one of these three survives. The only doubtful case is that the survivor is another pendant terminal $t'$. Then $X$ consists of $c(t)$ and the third terminal. Since $H$ has no parallel edges at $w$, $c(t')$ is neither of them, so it survives and is adjacent to $t'$.
\end{itemize}
This proves the claim. Edges between terminals do not affect the averaging property at the other vertices. By Tutte's theorem \cite{T63}, in its weighted form (see \cite{GGT06}), the straight-line drawing of $\Gs$ with the vertices at the points $P(v)$ has no crossings or overlaps. The suppressed vertices, including $x$ and $y$ where appropriate, lie on the corresponding segments, at distinct points and in the right order. Hence $P$ is injective on $\abs G$. \qed

\section{Examples and a check}

Every computation in this section uses public data and artificial networks: the catalogue of all graphs with up to 7 vertices distributed with the open-source library NetworkX, with randomly generated pipes.

\medskip\noindent\textbf{Series, branches and parallels.} Vertices of degree~2 in $\Gp$ are harmless. A branch whose end is not a terminal always spoils uniqueness, and so does a pair of parallel pipes. A branch that ends at a sensor does not by itself.

\medskip\noindent\textbf{The smallest obstruction to planarity.} Let $G$ have two non-terminal vertices, each joined to the three terminals. Then $\Gp=K_{3,3}$ and two sensors fail for every choice of pipes (Figure~\ref{fig:one}, c and d).

\medskip\noindent\textbf{Octahedron.} Let $G$ be the octahedron with the terminals on a face. Theorem~\ref{thm:main} gives uniqueness. The path condition of \cite[Theorem 7.1]{M26} does not decide this case: of the 153 pairs formed by vertices and pipe midpoints, it certifies~96.

\medskip\noindent\textbf{Comparison on small graphs.} We enumerated the connected simple graphs with 4 to 7 vertices and all sets of terminals for which $\Gp$ is simple, planar and 3-connected: 1{,}422 cases. Theorem~\ref{thm:main} gives uniqueness in all of them. The path condition of \cite{M26}, applied to all pairs of vertices and pipe midpoints, certifies every pair in~13. The two results are not in competition: the condition in \cite{M26} covers any number of sensors and applies pair by pair, while ours concerns two sensors and the whole network.

\medskip\noindent\textbf{Exact check.} For linear pipes, $P$ is affine along each pipe, so uniqueness can be tested exactly by intersecting segments with rational coordinates. We did this, with random rational conductances, for all connected simple graphs with 3 to 7 vertices and all sets of three terminals: 32{,}331 cases, of which 3{,}797 have uniqueness. All agree with Theorem~\ref{thm:main}. We repeated the check with a second set of random networks and stored a certificate for each case: when uniqueness fails, two different leaks with exactly the same readings; otherwise, a plane drawing of $H$. An independent program verifies them all. These computations cover small simple graphs with linear pipes; the independence of the laws and the case of parallel pipes rest on the proof.

\section{Related work}

Sufficiency relies on Tutte's theorem, and we claim no novelty for that ingredient. That flows in nonlinear resistive networks derive from a potential, which is the nonlinear form of reciprocity, is classical; see Brayton and Moser \cite{BM64}. Inverse problems for nonlinear circular planar networks, where one recovers the conductors from boundary data, are treated in \cite{J12}. Caputo, Hamdi and Knippel \cite{CHK18} identify a source on a graph from time records at two nodes, for a linear wave equation, under algebraic conditions on the graph matrix.

The closest work is that of Moln\"o and Sandberg \cite{MS24a,MS24b,M24,M26}. We have read the conference paper \cite{MS24b} only through its abstract and through Chapter~6 of \cite{M24}. In their terms, a source of known head plays the role of a third pressure sensor. The thesis \cite{M26} also remarks that three sensors on a face distinguish the leaks on that face. Theorem~\ref{thm:main} extends uniqueness to the whole network, under 3-connectivity, and adds the converse. The thesis announces a further manuscript, under review in June 2026, that we have not been able to consult.

To the best of our knowledge, the characterization in Theorem~\ref{thm:main} has not been published before. Our searches, in OpenAlex, Crossref, arXiv, zbMATH, HAL, DOAJ and OSTI up to 1 January 2027, covered mainly titles and abstracts.

\section{Limitations}

The result concerns identifiability, not accuracy. It assumes a single leak of known size, known demands and pipes, and readings without error. Two different leaks may have readings that differ by less than the precision of the instruments, so in practice more sensors may be needed even when Theorem~\ref{thm:main} guarantees uniqueness. The negative part is more robust: when the criterion fails, better instruments do not help, and one must add or move a sensor. A characterization for three or more sensors, and for a leak of unknown size, remains open here.

\section*{Declarations}

\noindent\textbf{Methodology and use of artificial intelligence.} The proofs, the programs, the literature search and the text were produced mainly with Claude (Anthropic), under the direction of the author. ChatGPT (OpenAI) was used to review earlier versions; its reviews suggested the separator argument and the route through Tutte's theorem.
The author posed the practical question (locating leaks in looped networks from very few pressure sensors, without customer meter data), required a search for prior work before any development and the exclusive use of public data, and decided the scope of the work and its publication. The responsibility for the content rests entirely with the author. The proof has not yet been reviewed by an independent mathematician.

\medskip\noindent\textbf{Competing interests.} The author works in the water sector. This is personal work, carried out without the participation of the author's employer.

\medskip\noindent\textbf{Data and code.} This work uses only public or computer-generated data, free software and published literature. It contains no data from any water utility or company. The ancillary folder \texttt{anc/} contains the programs, the certificates (\texttt{certificates\_1.jsonl} to \texttt{certificates\_3.jsonl}) and the independent verifier (\texttt{verify\_certificates.py}).

\end{document}